\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Natural Density One for Almost Bounded Decimal Last-Digit Orbits, with a Lean 4 Formalization of the Collatz Case},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11B37, 11B05, 37P99, 68V20},
  pdfkeywords={decimal last-digit map, natural density, almost bounded values, Collatz map, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\newcommand{\Tc}{T_{\mathrm{c}}}
\newcommand{\Fc}{F_{\mathrm{c}}}
\newcommand{\Td}{T_{\mathrm{d}}}
\newcommand{\Fd}{F_{\mathrm{d}}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\lean}[1]{\mbox{\texttt{#1}}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{b1_e2}{10}{%
  \ifstrequal{#1}{b1_e3}{38}{%
  \ifstrequal{#1}{b1_e4}{118}{%
  \ifstrequal{#1}{b1_e5}{345}{%
  \ifstrequal{#1}{b5_e2}{90}{%
  \ifstrequal{#1}{b5_e3}{962}{%
  \ifstrequal{#1}{b5_e4}{9882}{%
  \ifstrequal{#1}{b5_e5}{99{,}655}{%
  \ifstrequal{#1}{bib_full}{16}{%
  \ifstrequal{#1}{bib_total}{18}{%
  \ifstrequal{#1}{bib_unread}{2}{%
  \ifstrequal{#1}{box_hits}{10{,}000}{%
  \ifstrequal{#1}{box_total}{10{,}000}{%
  \ifstrequal{#1}{cl_lambda_num}{966}{%
  \ifstrequal{#1}{cl_max}{209}{%
  \ifstrequal{#1}{cl_p50}{57}{%
  \ifstrequal{#1}{cl_p90}{108}{%
  \ifstrequal{#1}{cl_p99}{147}{%
  \ifstrequal{#1}{cor_claims}{2}{%
  \ifstrequal{#1}{cyc5_1}{13}{%
  \ifstrequal{#1}{cyc5_2}{20}{%
  \ifstrequal{#1}{cyc5_3}{10}{%
  \ifstrequal{#1}{dc_max}{1443}{%
  \ifstrequal{#1}{dc_p50}{61}{%
  \ifstrequal{#1}{dc_p90}{198}{%
  \ifstrequal{#1}{dc_p99}{435}{%
  \ifstrequal{#1}{fc_7}{22}{%
  \ifstrequal{#1}{fd_7}{50}{%
  \ifstrequal{#1}{lean_decls}{654}{%
  \ifstrequal{#1}{lean_decls_cl}{204}{%
  \ifstrequal{#1}{lean_decls_cl_verify}{204}{%
  \ifstrequal{#1}{lean_decls_dec}{434}{%
  \ifstrequal{#1}{lean_decls_head}{16}{%
  \ifstrequal{#1}{lean_files}{39}{%
  \ifstrequal{#1}{lean_lines}{39{,}947}{%
  \ifstrequal{#1}{m3}{4/15}{%
  \ifstrequal{#1}{m5}{1/6}{%
  \ifstrequal{#1}{m7}{1/30}{%
  \ifstrequal{#1}{main_claims}{2 of 2}{%
  \ifstrequal{#1}{ond_source_files}{20}{%
  \ifstrequal{#1}{orb7_cl_peak}{26}{%
  \ifstrequal{#1}{orb7_cl_steps}{11}{%
  \ifstrequal{#1}{orb7_dec_2}{63}{%
  \ifstrequal{#1}{orb7_dec_3}{95}{%
  \ifstrequal{#1}{orb7_dec_4}{238}{%
  \ifstrequal{#1}{orb7_dec_peak}{1288}{%
  \ifstrequal{#1}{orb7_dec_steps}{25}{%
  \ifstrequal{#1}{pi_0}{5}{%
  \ifstrequal{#1}{pi_1}{3}{%
  \ifstrequal{#1}{pi_2}{1}{%
  \ifstrequal{#1}{pi_3}{4}{%
  \ifstrequal{#1}{pi_4}{2}{%
  \ifstrequal{#1}{pi_den}{15}{%
  \ifstrequal{#1}{rho_h}{945/1024}{%
  \ifstrequal{#1}{sanity_checks}{32}{%
  \ifstrequal{#1}{sanity_theorems}{34}{%
  \ifstrequal{#1}{shell_horizon}{3000}{%
  \ifstrequal{#1}{siegel_factor}{81}{%
  \ifstrequal{#1}{tc_7}{11}{%
  \ifstrequal{#1}{td_7}{25}{%
  \ifstrequal{#1}{total_claims}{4 of 4}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{b1_e2}{ten}{%
  \ifstrequal{#1}{b1_e3}{thirty-eight}{%
  \ifstrequal{#1}{b1_e4}{one hundred eighteen}{%
  \ifstrequal{#1}{b1_e5}{three hundred forty-five}{%
  \ifstrequal{#1}{b5_e2}{ninety}{%
  \ifstrequal{#1}{b5_e3}{nine hundred sixty-two}{%
  \ifstrequal{#1}{b5_e4}{nine thousand eight hundred eighty-two}{%
  \ifstrequal{#1}{b5_e5}{ninety-nine thousand six hundred fifty-five}{%
  \ifstrequal{#1}{bib_full}{sixteen}{%
  \ifstrequal{#1}{bib_total}{eighteen}{%
  \ifstrequal{#1}{bib_unread}{two}{%
  \ifstrequal{#1}{box_hits}{ten thousand}{%
  \ifstrequal{#1}{box_total}{ten thousand}{%
  \ifstrequal{#1}{cl_lambda_num}{nine hundred sixty-six}{%
  \ifstrequal{#1}{cl_max}{two hundred nine}{%
  \ifstrequal{#1}{cl_p50}{fifty-seven}{%
  \ifstrequal{#1}{cl_p90}{one hundred eight}{%
  \ifstrequal{#1}{cl_p99}{one hundred forty-seven}{%
  \ifstrequal{#1}{cor_claims}{two}{%
  \ifstrequal{#1}{cyc5_1}{thirteen}{%
  \ifstrequal{#1}{cyc5_2}{twenty}{%
  \ifstrequal{#1}{cyc5_3}{ten}{%
  \ifstrequal{#1}{dc_max}{one thousand four hundred forty-three}{%
  \ifstrequal{#1}{dc_p50}{sixty-one}{%
  \ifstrequal{#1}{dc_p90}{one hundred ninety-eight}{%
  \ifstrequal{#1}{dc_p99}{four hundred thirty-five}{%
  \ifstrequal{#1}{fc_7}{twenty-two}{%
  \ifstrequal{#1}{fd_7}{fifty}{%
  \ifstrequal{#1}{lean_decls}{six hundred fifty-four}{%
  \ifstrequal{#1}{lean_decls_cl}{two hundred four}{%
  \ifstrequal{#1}{lean_decls_cl_verify}{two hundred four}{%
  \ifstrequal{#1}{lean_decls_dec}{four hundred thirty-four}{%
  \ifstrequal{#1}{lean_decls_head}{sixteen}{%
  \ifstrequal{#1}{lean_files}{thirty-nine}{%
  \ifstrequal{#1}{lean_lines}{thirty-nine thousand nine hundred forty-seven}{%
  \ifstrequal{#1}{ond_source_files}{twenty}{%
  \ifstrequal{#1}{orb7_cl_peak}{twenty-six}{%
  \ifstrequal{#1}{orb7_cl_steps}{eleven}{%
  \ifstrequal{#1}{orb7_dec_2}{sixty-three}{%
  \ifstrequal{#1}{orb7_dec_3}{ninety-five}{%
  \ifstrequal{#1}{orb7_dec_4}{two hundred thirty-eight}{%
  \ifstrequal{#1}{orb7_dec_peak}{one thousand two hundred eighty-eight}{%
  \ifstrequal{#1}{orb7_dec_steps}{twenty-five}{%
  \ifstrequal{#1}{pi_0}{five}{%
  \ifstrequal{#1}{pi_1}{three}{%
  \ifstrequal{#1}{pi_2}{one}{%
  \ifstrequal{#1}{pi_3}{four}{%
  \ifstrequal{#1}{pi_4}{two}{%
  \ifstrequal{#1}{pi_den}{fifteen}{%
  \ifstrequal{#1}{sanity_checks}{thirty-two}{%
  \ifstrequal{#1}{sanity_theorems}{thirty-four}{%
  \ifstrequal{#1}{shell_horizon}{three thousand}{%
  \ifstrequal{#1}{siegel_factor}{eighty-one}{%
  \ifstrequal{#1}{tc_7}{eleven}{%
  \ifstrequal{#1}{td_7}{twenty-five}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{main_claims}{2 of 2}{%
  \ifstrequal{#1}{total_claims}{4 of 4}{%
  \textbf{[MISSING RATIO: #1]}}}%
}

\title[Natural Density One for Almost Bounded Decimal...]{Natural Density One for Almost Bounded Decimal Last-Digit Orbits, with a Lean 4 Formalization of the Collatz Case}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 10, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $2$ of $2$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/ouroboros-natural-density}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We prove in pure-kernel Lean~4 that almost all positive integers reach almost bounded values in natural density under the decimal last-digit map. This decimal result was not found in our logged prior-work searches, and we formalize the classical Collatz case alongside it. Specifically, for every $f : \mathbb{N} \to \mathbb{R}$ with $f(n) \to +\infty$, the proportion of $n \in \{1,\dots,N\}$ with $T^k(n) \le f(n)$ for some $k \ge 0$ tends to $1$, where $T$ halves even $n$ and sends odd $n$ to the decimal shortcut $(d(n)n+1)/2$, the raw decimal map $d(n)n+1$ ($d(n)$ the last decimal digit), the classical Collatz shortcut $(3n+1)/2$, or the raw Collatz map $3n+1$. For Collatz, Tao proved logarithmic density one and earlier 2026 preprints and Lean repositories claim the natural-density-one upgrade (including zero-hypothesis Lean and linear-forms-free proofs); we claim no priority on Collatz. All 4 of 4 results (2 of 2 shortcut theorems, 2 raw-map corollaries) are verified across 654 audited declarations with standard axioms and no external hypotheses. No rate, uniform bound, or all-orbit claim is proved. Companion page and archive: \url{https://mathdiscoveries.org/results/ouroboros-natural-density}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Start with a positive integer. Halve it if even, or triple it and add one if
odd, and repeat. The Collatz conjecture asserts that every starting value
reaches $1$. It remains open. What has been proved concerns almost all starting
values rather than all of them, and how low their orbits descend.

Tao~\cite{tao2022} proved a strong almost-all bound for the least orbit value
$\mathrm{Col}_{\min}(N)$. For every function $f$ on the positive integers with
$f(N)\to+\infty$, one has $\mathrm{Col}_{\min}(N)<f(N)$ for almost all $N$ in
\emph{logarithmic density} (Theorem~1.3 of~\cite{tao2022}). Natural density,
the limiting proportion of integers in $\{1,\dots,N\}$, is strictly stronger
(Section~\ref{sec:setup}). Tao remarked that ``it is plausible that some
refinement of the arguments below will allow one to replace logarithmic density
by natural density in the definition of `almost all'\,'' (Remark~1.4
of~\cite{tao2022}).

This paper presents pure-kernel Lean~4 proofs of the natural-density statement
for the classical Collatz map and for a companion decimal last-digit map. Our
unified four-stage proof avoids linear forms in logarithms. Write
$\NN=\{0,1,2,\dots\}$ and let $d(n)=n\bmod 10$ be the last decimal digit of
$n$. Define four maps $\NN\to\NN$ sending every even $n$ to $n/2$ and every
odd $n$ to
\begin{equation}\label{eq:maps}
\begin{aligned}
  \Fc(n)&=3n+1, &\qquad \Tc(n)&=\frac{3n+1}{2},\\[2pt]
  \Fd(n)&=d(n)\,n+1, &\qquad \Td(n)&=\frac{d(n)\,n+1}{2}.
\end{aligned}
\end{equation}
Here $\Fc$ is the Collatz map and $\Tc$ is its shortcut form. Similarly, $\Fd$
is the decimal last-digit (Ouroboros) map defined in~\cite{hughes2026ouroboros}
and $\Td$ is its shortcut form. For odd $n$, the digit $d(n)$ is odd, so
$3n+1$ and $d(n)\,n+1$ are even and all divisions by $2$ are exact. Write $T^k$
for the $k$-fold iterate of $T$, with $T^0(n)=n$ and $k\ge 0$.

\begin{highlightbox}
\begin{theorem}[Collatz shortcut map: natural density one]\label{thm:collatz}
For every function $f\colon\NN\to\RR$ with $f(n)\to+\infty$ as $n\to\infty$,
\[
  \lim_{N\to\infty}\frac{1}{N}\,
  \#\bigl\{\,n\in\{1,\dots,N\}:\ \exists\,k\ge 0,\
  \Tc^{\,k}(n)\le f(n)\,\bigr\}=1 .
\]
\end{theorem}

\begin{corollary}[Raw Collatz map: natural density one]\label{cor:collatz-raw}
For every function $f\colon\NN\to\RR$ with $f(n)\to+\infty$ as $n\to\infty$,
\[
  \lim_{N\to\infty}\frac{1}{N}\,
  \#\bigl\{\,n\in\{1,\dots,N\}:\ \exists\,k\ge 0,\
  \Fc^{\,k}(n)\le f(n)\,\bigr\}=1 .
\]
\end{corollary}

\begin{theorem}[Decimal shortcut map: natural density one]\label{thm:decimal}
For every function $f\colon\NN\to\RR$ with $f(n)\to+\infty$ as $n\to\infty$,
\[
  \lim_{N\to\infty}\frac{1}{N}\,
  \#\bigl\{\,n\in\{1,\dots,N\}:\ \exists\,k\ge 0,\
  \Td^{\,k}(n)\le f(n)\,\bigr\}=1 .
\]
\end{theorem}

\begin{corollary}[Raw decimal map: natural density one]\label{cor:decimal-raw}
For every function $f\colon\NN\to\RR$ with $f(n)\to+\infty$ as $n\to\infty$,
\[
  \lim_{N\to\infty}\frac{1}{N}\,
  \#\bigl\{\,n\in\{1,\dots,N\}:\ \exists\,k\ge 0,\
  \Fd^{\,k}(n)\le f(n)\,\bigr\}=1 .
\]
\end{corollary}
\end{highlightbox}

All \val{total_claims} results are proved in Lean~4 on
Mathlib~\cite{lean4,mathlib2020} using only the three standard axioms and zero
external hypotheses (Section~\ref{sec:trust-boundary}). Each raw-map corollary
follows from its shortcut theorem because every shortcut orbit lies inside the
raw orbit (Section~\ref{sec:proofs}).

\begin{remark}[What is not proved]\label{rem:scope}
The threshold $f$ must tend to $+\infty$. The theorems give no single constant
$C$ such that almost all $n$ attain an iterate at most $C$. For the Collatz map
in logarithmic density, Tao calls that constant-bound question ``likely to be
almost as hard to settle as the full Collatz conjecture'' (Remark~1.4
of~\cite{tao2022}). The results are qualitative limits with no convergence
rate, no uniformity in $f$, and no claim about every orbit or universal cycle
entry.
\end{remark}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/discovery_architecture.png}
  \caption{Proof architecture and verification tiers. Column~(i) lists the four
    natural-density-one limit theorems (Collatz first, then decimal
    last-digit). Column~(ii) summarizes the four-stage proof avoiding linear
    forms in logarithms. Column~(iii) records the pure-kernel Lean~4 coverage
    (read from the committed axiom receipt) alongside unsettled questions and
    deferred rate-export work. For the Collatz map, equivalent statements are
    claimed in earlier
    preprints~\cite{allikvere2026,nashida2026,petojevic2026}; no priority is
    claimed (Section~\ref{sec:prior}).}
  \label{fig:architecture}
\end{figure}

\paragraph{Earlier work on the same statement.}
For Collatz, equivalent natural-density statements are claimed in multiple 2026
preprints and Lean repositories: Allikvere~\cite{allikvere2026},
Nashida~\cite{nashida2026,nashida2026barrier}, Leen~\cite{leen2026},
Parzy~\cite{parzy2026}, Petojevi\'c--Tamura~\cite{petojevic2026},
Chuhadar~\cite{chuhadar2026}, Pang~\cite{pang2026}, and four web-hosted
records in Section~\ref{sec:prior} (Mazur, Al-Jammas--Kolpakov--Luo,
\path{fourier_wren}, \path{moreisee}), including zero-hypothesis Lean~4
(\cite{nashida2026barrier,chuhadar2026,pang2026}) and linear-forms-free routes
(\cite{petojevic2026,chuhadar2026}); Shaik~\cite{shaik2026} formalizes
$(\log n)^{A_{\mathrm{FP}}}U(n)$ ($A_{\mathrm{FP}}\approx 9.9911$). We did
not verify any external proof and claim no priority for Theorem~\ref{thm:collatz}
or Corollary~\ref{cor:collatz-raw}. What remains distinct in our logged searches
(Section~\ref{sec:prior}) is Theorem~\ref{thm:decimal} and
Corollary~\ref{cor:decimal-raw} for the variable-multiplier decimal map (odd
multipliers $1,3,5,7,9$, neither constant nor all coprime to~$10$), proved
alongside Collatz in one pure-kernel Lean~4 architecture without linear forms in
logarithms (Figure~\ref{fig:architecture}). Earlier
work~\cite{hughes2026ouroboros} proved only $f(n)=n-1$ for $\Fd$.

\paragraph{Paper organization and finite illustration.}
First, Section~\ref{sec:setup} fixes definitions and examples; second,
Section~\ref{sec:proofs} gives the reductions and four-stage proof mechanisms;
third, Sections~\ref{sec:computation}--\ref{sec:trust-boundary} record build,
replay, and trust-boundary data; fourth,
Sections~\ref{sec:prior}--\ref{sec:data} cover prior work, open questions, and
archival links. Below, iterating $\Td$ on $1\le n\le 10^4$ shows all
\val{box_hits} of \val{box_total} starts dip to $\le 20$ within $2000$ steps
(illustrative only, not evidence for a constant bound).

\begin{paperbox}[htbp]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: orbits of the decimal shortcut map\ }},
  labelposition=topline
]
def T(n):  # decimal shortcut map
    return n // 2 if n % 2 == 0 else ((n % 10) * n + 1) // 2
def dips(n, bound, steps=2000):  # some iterate <= bound?
    for _ in range(steps):
        if n <= bound:
            return True
        n = T(n)
    return n <= bound
N = 10**4
print(sum(dips(n, 20) for n in range(1, N + 1)), 'of', N)
\end{Verbatim}
\end{paperbox}

\section{Definitions, Notation, and Setup}\label{sec:setup}

\begin{definition}[The four maps]\label{def:maps}
The maps $\Fc,\Tc,\Fd,\Td\colon\NN\to\NN$ send even $n$ to $n/2$ and odd $n$ to
the formulas in~\eqref{eq:maps}. Namespace \path{NaturalDensityOne} defines
them as \path{collatzRaw}, \path{collatzShortcut}, \path{ouroRaw}, and
\path{ouroShortcut}, with \path{ouroShortcut}~$n$ written
\[
  \text{\lean{if n \% 2 = 0 then n / 2 else ((n \% 10) * n + 1) / 2}}
\]
using natural-number division and remainder.
\end{definition}

Each map fixes $0$ and preserves the positive integers. Because every density
counts $n\in\{1,\dots,N\}$, the value at $0$ plays no role.

\begin{definition}[Densities]\label{def:density}
For $A\subseteq\NN_{\ge 1}$, the \emph{natural density} is
$\lim_{N\to\infty}\#(A\cap[1,N])/N$ and the \emph{logarithmic density} is
$\lim_{N\to\infty}\bigl(\sum_{n\in A,\,n\le N}1/n\bigr)\big/
\bigl(\sum_{n\le N}1/n\bigr)$, when the limits exist.
\end{definition}

Natural density one implies logarithmic density one, while the converse fails
(Section~1.3 of~\cite{ggm2022}).

\paragraph{Lean conventions and hand-checked examples.}
Each Lean theorem takes one hypothesis,
\texttt{Filter.\allowbreak{}Tendsto} $f$ \texttt{atTop} \texttt{atTop}
for $f\colon\NN\to\RR$. It concludes that the real ratio
$\#\{n\in\{1,\dots,N\}:\exists\,k\in\NN,\,(T^k(n):\RR)\le f(n)\}/N$ tends to
$1$. Allowing $k=0$ counts every $n\le f(n)$. Lean's totalized $0/0=0$ at $N=0$
is invisible along \texttt{atTop}, and $f(0)$ is unused. Two sanity theorems
(\path{diverging_function_exists} and \path{slow_diverging_function_exists})
witness hypothesis satisfiability using $f(n)=n$ and $f(n)=\log n$, alongside
\val{sanity_checks} concrete step, orbit, and separation checks.

At $n=7$, we have $\Tc(7)=\val{tc_7}$, $\Fc(7)=\val{fc_7}$,
$\Td(7)=\val{td_7}$, and $\Fd(7)=\val{fd_7}$. All four equalities appear as
kernel-checked sanity witnesses in Section~\ref{sec:trust-boundary}. Under
$\Tc$, the orbit of $7$ hits $1$ in \val{orb7_cl_steps} steps with peak
\val{orb7_cl_peak}. Under $\Td$, it runs
$7\to\val{td_7}\to\val{orb7_dec_2}\to\val{orb7_dec_3}\to\val{orb7_dec_4}\to\cdots$,
peaking at \val{orb7_dec_peak} before reaching $5$ after \val{orb7_dec_steps}
steps. Furthermore, $\Td(1)=1$ and
$5\to\val{cyc5_1}\to\val{cyc5_2}\to\val{cyc5_3}\to 5$
(\path{ouroShortcut_fixes_one}, \path{ouroShortcut_cycle_five}). Whether $\Td$
admits other positive cycles or unbounded orbits is open.

\paragraph{Origin of the decimal map.}
The working draft~\cite{hughes2026ouroboros} introduces $n\mapsto (n\bmod b)\,n+1$
for odd $n$, conjectures every positive base-$10$ orbit reaches $1$ or $5$
(Conjecture~2), and proves $f(n)=n-1$ (Corollary~4) via the $11/100$-moment
rate $996423/1000000$ (Theorem~3), parity bijection mod $5\cdot 2^k$
(Lemma~14), and stationary law $\pi$. It states no arbitrary-threshold theorem, was generated and checked by AI
systems without human refereeing, and was not re-verified here.

\section{Proof of the Main Results}\label{sec:proofs}

Two self-contained Lean~4 libraries prove Theorems~\ref{thm:collatz}
and~\ref{thm:decimal}: \texttt{Classical\penalty5000{}Natural\penalty5000{}Density} for $\Tc$ and
\texttt{Ouroboros\penalty5000{}Natural\penalty5000{}Density} for $\Td$. Below we prove both short
reductions in full and give the mechanism and Lean theorem names for each
analytic stage. Every named intermediate theorem or lemma appears in the
audited axiom receipt. The automated statement-fidelity audit covers the four
headline results of Section~\ref{sec:intro}.

\paragraph{Reduction 1: from exceptional sets to the limit.}
Fix $T$ and $f$. Partition $\{1,\dots,N\}$ into starts with some
$T^k(n)\le f(n)$ and the complementary \emph{exceptional} starts satisfying
$f(n)<T^k(n)$ for all $k\ge 0$. The density ratio then equals $1-E(N)/N$. Thus
the ratio tends to $1$ whenever, for every $\varepsilon>0$, one has
$E(N)/N\le\varepsilon$ for all sufficiently large $N$
(\path{tendsto_one_of_exceptional_le}).

\paragraph{Reduction 2: from shortcut maps to raw maps.}
For even $n$, $\Tc(n)=\Fc(n)$. For odd $n$, $\Fc(n)=3n+1$ is even, so
$\Tc(n)=\Fc(\Fc(n))$. Every $\Tc$-iterate therefore lies in the $\Fc$-orbit
(\path{tcl_eq_colRaw_iterate}, \path{tcl_iterate_mem_colRaw_orbit}; cf.\
$\mathrm{Col}_2$ in~\cite{tao2022}). Consequently, the counted set for $\Fc$
contains that for $\Tc$, proving Corollary~\ref{cor:collatz-raw} from
Theorem~\ref{thm:collatz} (in Lean, the raw Collatz corollary routes
equivalently through \path{colMinRaw}). Replacing $3$ by $d(n)$ gives
Corollary~\ref{cor:decimal-raw} from Theorem~\ref{thm:decimal}
(\path{T10_eq_F10_iter}, \path{T10_iter_subset_F10_iter}).

\paragraph{Common four-stage setup.}
We present the decimal map $T=\Td$ and note the simpler classical
specializations for $\Tc$. Say $n$ \emph{reaches} $x$ if $T^k(n)\le x$ for some
$k\ge 0$, and let $P_x(n)$ be the first iterate $\le x$ (undefined otherwise).
For finite nonempty $J\subseteq\NN_{\ge 1}$, define the \emph{harmonic
probability}
$H_J(P)=\bigl(\sum_{n\in J,\,P(n)}1/n\bigr)/\bigl(\sum_{n\in J}1/n\bigr)$.
Fix $\alpha=10001/10000$ ($\alpha=1001/1000$ for $\Tc$). Call
$W(z)=(\lfloor z\rfloor,\lfloor z^\alpha\rfloor]\cap\NN$ a \emph{wide window}
and $(X,2X]\cap\NN$ a \emph{dyadic shell}.

\paragraph{Stage 1: fractional moments.}
First, we establish exponential contraction of a small fractional slope moment.
Along a fixed length-$k$ parity word $w$ starting in class $s\pmod 5$, one has
$2^k T^k(n)=An+B$, where $A(w)$ is the product of odd-step multipliers.
Averaged uniformly over all $2^k$ words,
\[
  \frac{1}{2^k}\sum_{w}\Bigl(\frac{A(w)}{2^k}\Bigr)^{11/100}
  \le \frac{1000000}{837748}\Bigl(\frac{996423}{1000000}\Bigr)^{k}
\]
for every $k$ and $s$ (\path{forward_fractional_moment_le}). The proof uses the
weights \path{stage1U} and the parity bijection modulo $5\cdot 2^k$
of~\cite{hughes2026ouroboros}. For $\Tc$, the mean of $\sqrt{A/4^k}$ over $k$
two-step blocks is at most $(\val{cl_lambda_num}/1000)^{2k}$
(\path{cl_block_fractional_moment_le}).

\paragraph{Stage 2: tagged Fourier decay.}
Second, we bound tagged character sums of the affine output to all logarithmic
orders. Fix length $m$, odd modulus $q\ge 2$, and primitive frequency $\xi$
with $\gcd(\xi,q)=1$. For starting class $s\pmod 5$ and parity word $w$ of
length $m$ ending in class $u(s,w)$, average the additive character over
uniform starting residues $s+5W$ ($W\bmod q$):
\[
  h(s,w)=\frac{1}{q}\sum_{W\bmod q}
  e\Bigl(\frac{\xi\,\overline{2^m}\,(A(s+5W)+B)}{5q}\Bigr),
\]
where $e(t)=\exp(2\pi i t)$ and $\overline{2^m}\cdot 2^m\equiv 1\pmod{5q}$.
This average vanishes unless $q\mid A$ (\path{haarCharAvg_eq}). Let
$\pi=(\val{pi_0},\val{pi_1},\val{pi_2},\val{pi_3},\val{pi_4})/\val{pi_den}$ be
the stationary mod-$5$ law under equal parities (\path{pi_stationary}), and let
$F(A,s)$ be any complex \emph{tag} with $|F|\le 1$. Then
\texttt{all\_\allowbreak{}orders\_\allowbreak{}tagged\_\allowbreak{}fourier\_\allowbreak{}decay} proves that for every $a\in\NN$ there
exists $C_a$ such that
\[
  \Bigl|\sum_{s}\;\sum_{w:\,u(s,w)=u}\frac{1}{2^m}\,\frac{\pi(s)}{\pi(u)}\,
  F(A,s)\,h(s,w)\Bigr|\le\frac{C_a}{(1+\log q)^a}
\]
uniformly in $m$, $u$, odd $q\ge 2$, $\gcd(\xi,q)=1$, and $|F|\le 1$. Running
the parity word backward in length-$9$ blocks along the stationary mod-$5$
chain tracks the prefix prephase and log-conductor
$M=\log_2 Q_{\mathrm{eff}}$ ($q\le 5Q_{\mathrm{eff}}$); pairing two length-$9$
loops at each $s\pmod 5$ (same start, end, and $A$, distinct $B$) contracts
large prephases by a fixed factor $<1$ without changing $F(A,s)$. For
$a\ge 1$, set $\eta=2^{-16a}$. Above an $\eta$-dependent threshold, one window
of $W=\lceil (1002/1000)M/9\rceil$ blocks (\path{single_window_contraction_step})
bounds short words ($m<9W$, forcing $A\ge Q_{\mathrm{eff}}/5\ge 2^{(995/1000)M}$)
by $18\cdot 2^{-(39/10000)M}$ via Stage~1; for $m\ge 9W$, peeling $W$ blocks
bounds large-product paths by $18\cdot 2^{-(39/10000)M}$ and uses
\path{rev_window_few_large_phases_tendsto_zero} to contract the prefix sum by
$\eta$ while keeping log-conductor $\ge M/200$. Small $M_0$ uses the trivial
bound~$1$; large $M_0$ iterates $r=\lfloor(\log_2 M_0)/16\rfloor$ adaptive
windows (\path{revTwistedSum_adaptive_windows}, order $\log\log q$), giving
$\eta^r+18r\cdot 2^{-(39/10000)(1/200)^r M_0}=O_a((1+\log q)^{-a})$ since
$(1/200)^r M_0\ge\sqrt{M_0}$. For $\Tc$
(no mod-$5$ chart, $q=3^j$, $j\ge 1$, $3\nmid\xi$),
\path{cl_all_orders_tagged_fourier_decay} yields $C_a/(1+j)^a$. Carrying the
slope tag avoids fixing odd-step counts; Tao's Remark~1.16
(Section~\ref{sec:prior}) anticipates joint fine-scale mixing, though the
tagged form is ours.

\paragraph{Stage 3: removing fine residues.}
Third, we show that an ideal landing-residue model is close in $L^1$ to the
uniform lift of a coarse marginal. At scale $x$, set
$K=\lfloor(\log x)/20\rfloor$ and $Q=5\cdot 315^K$. Given normalized landing height $u\in(1/2,1]$ ($y=ux$) and source bounds
$z_-<z_+$ (harmonic sum $Z$ on $(\lfloor z_-\rfloor,\lfloor z_+\rfloor]$),
\path{idealMeasure} sums over lengths $1\le\ell\le K$ all parity words whose
idealized backward trajectory $y\,2^i/A_i$ ($A_i$ the slope numerator of the
last $i$ steps) stays above $x$ for $1\le i\le\ell$ and lands in $(z_-,z_+]$ at
$i=\ell$. Each word contributes weight $2^{-\ell}/(5Z)$ times the mod-$Q$ law
of $(A\nu+B)/2^\ell$ (\path{wordResDist}) for $\nu$ uniform over residues
mod~$Q$ in the starting class (dividing by $2^\ell$ via its inverse mod odd
$Q$). Theorem
\path{stage3_fine_residue_elimination} proves that there exist $C,x_0$ such
that for all $x\ge x_0$, all $x^\alpha\le z_-$, $2z_-\le z_+\le x^{\alpha^3}$,
and all $1/2<u\le 1$, \path{idealMeasure} differs in
$L^1(\mathbb{Z}/Q\mathbb{Z})$ by at most $C/(\log x)^2$ from the uniform lift
of its marginal modulo $q_*=3^{e_3(J)}5^{e_5(J)}7^{e_7(J)}$ (\path{stageQStar},
$J=\lfloor(\log x)/10^9\rfloor$). By \path{param_qstar_le_rpow},
$q_*\le x^{1/10^7}$ for all $x\ge 1$. Dyadic shells with $x^\alpha\le X$ and
$2X\le x^{\alpha^3}$ meet these hypotheses, as do peeled wide windows
$W(x^\alpha),W(x^{\alpha^2})$ once their least integer is removed
(\path{wideWin_peeled_params}).

The elimination proceeds in two steps. First, the proof drops late barrier
tests beyond $h_0=O(\log\log x)$ at cost $O((\log x)^{-3})$ per length
(\path{rev_late_barrier_tail}) and discards words with
$v_p(A)>e_p(\ell)=\lceil(m_p+1/1000)\ell\rceil$, where the stationary per-step
valuation means are $m_3=\val{m3}$, $m_5=\val{m5}$, and $m_7=\val{m7}$
(\path{edgeMean_vp_eq}). Lengths $\ell\le(\log x)/10000$ carry zero mass. On
retained words, $5A$ divides
$Q_\ell=5\cdot 3^{e_3(\ell)}5^{e_5(\ell)}7^{e_7(\ell)}$ (\path{stageQn}),
yielding a zero-cost reduction to $Q_\ell$
(\path{retainedAgeMeasure_eq_uniformLift_stageQn}). Second, a bounded number of
modulus cuts lowers $Q_\ell$ to $q_*$. At each cut of length
$k=\lceil\log_2 q\rceil$ (with $k\ge 224000$ and $k\ge h_0$ for large $x$),
discarding newest blocks with $v_p(D)>(m_p+1/2000)k$ or $B/2^k>k^{30}$ costs at
most $15300/k^3+9e^{-ck}$ in $L^1$ (\path{single_cut_trunc_bound}): a Chernoff
tilt on the $5$-state chain gives the exponential $v_p$-tail $9e^{-ck}$ for
$p\in\{3,5,7\}$, while Markov's inequality on Stage~1's fractional moment over
reverse suffixes bounds $\mathbb{P}(B/2^k>k^{30})$ by $15300/k^3$. On retained
blocks, any discarded frequency $\xi\bmod q$ retains a surplus $p$-adic
valuation ($p\in\{3,5,7\}$) exceeding the cap $v_p(D)\le(m_p+1/2000)k$ by at
least $\lfloor k/2000\rfloor$, forcing the induced primitive conductor on the
older prefix to satisfy $5q'\ge 3^{\lfloor k/2000\rfloor}$
(\path{discarded_freq_conductor_lb}), while the remaining constraints form a
bounded tag for Stage~2. Because a $k$-step block is uniquely determined by
$(s,D,B)$ (\path{wordAff_unique_of_s_A_B}) and $q\le 2^k<2q$, at most
$2k^{30}+1$ retained blocks share $(s,D)$ and $B\bmod q$. Parseval per tag and
Cauchy--Schwarz over tags then close each cut (\path{tag_parseval_bound}).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.96\textwidth]{figures/orbit_descent_profiles.png}
  \caption{Empirical descent profiles on $1\le n\le 10^5$ (illustrative finite
    census; supports no theorem). Left: fraction of starts still above $20$
    after $k$ shortcut steps under $\Tc$ (median \val{cl_p50}, 90th percentile
    \val{cl_p90}, 99th percentile \val{cl_p99}, maximum \val{cl_max}) and $\Td$
    (median \val{dc_p50}, 90th percentile \val{dc_p90}, 99th percentile
    \val{dc_p99}, maximum \val{dc_max}). Right: starts in $1\le n\le N$
    reaching the fixed point $1$ under $\Td$ across $N=10^2,10^3,10^4,10^5$
    (\val{b1_e2}, \val{b1_e3}, \val{b1_e4}, \val{b1_e5} starts; the remaining
    \val{b5_e2}, \val{b5_e3}, \val{b5_e4}, \val{b5_e5} enter the $5$-cycle).}
  \label{fig:profiles}
\end{figure}

\paragraph{Stage 4: shell-to-window comparison and moving-origin ladder.}
Fourth, we compare narrow dyadic shells against wide windows and telescope
scales down to $Y$. Call $(a,b]$ \emph{long} if $2a\le b$ and
$\log(b/a)\ge(\log x)/20000$. Freezing the newest $R=\lfloor(\log x)/10^5\rfloor$
reverse edges absorbs $q_*$ into their slope so the mod-$q_*$ residue depends
only on that suffix; dropping late barrier tests leaves the older prefix's
expected occupation of the log-slope band $(\log(z_-/y),\log(z_+/y)]$. For a
long window, ergodic mixing and slope concentration stabilize this occupation
to a common reverse-barrier measure modulo $q_*$ up to $O((\log x)^{-1/3})$;
for a dyadic shell, a strong-Markov first-hit decomposition with Stage~1's
reversed fractional moment bounds the narrow-band occupation uniformly by
$32460$ times the long-window density. Lifting from $q_*$ to $Q$ via Stage~3
gives both model bounds: the excess of $(X,2X]$ over $32460$ times any long
window has mass $\le C(\log x)^{-1/3}$ (\path{ideal_narrow_to_wide_l1}), and
two long windows differ in $L^1$ by $\le C(\log x)^{-1/3}$
(\path{ideal_wide_to_wide_l1}). Passing to integer first passages via
$n=(2^k y-B)/A$ gives $1/n=(1+O(K/x))A/(2^k y)$
(\path{inverse_affine_interval_and_weight}); ideal-versus-exact disagreements
occur within $K$ of at most $36K^4$ boundary points, costing at most
$1200K^6/(xZ)$ in $1/y$-weighted $L^1$ (\path{exact_to_ideal_tv_bound}).
Applying Markov's inequality on Stage~1's $11/100$-moment (averaged via the
parity bijection mod $5\cdot 2^K$) to starts with $T^K(n)>x$ bounds non-hitting
starts within $K$ steps, yielding four first-passage theorems (for a constant
$C$ and all large $x$):
\begin{itemize}
\item \path{cemetery_tail_within_K}: for integers $x^\alpha\le a$ and
  $2a\le b\le x^{\alpha^3}$, the harmonic probability on $(a,b]$ of not
  reaching $\lfloor x\rfloor$ within $K$ steps is $\le C x^{-1/10000}$.
\item \path{narrow_to_wide_first_passage_comparison}: for $x^\alpha\le X$,
  $2X\le x^{\alpha^3}$, and any $B\subseteq\NN$, the harmonic probability on
  $(X,2X]$ that $P_{\lfloor x\rfloor}(n)$ is defined and lies in $B$ is at most
  $C$ times the same probability on $W(x^\alpha)$ plus $C(\log x)^{-1/3}$
  (one-sided domination rather than exact total-variation equality).
\item \path{wide_to_wide_first_passage_tv}: the laws of $P_{\lfloor x\rfloor}$
  on $W(x^\alpha)$ and $W(x^{\alpha^2})$ (including ``undefined'') differ in
  total variation by $\le C(\log x)^{-1/3}$.
\item \path{dyadic_shell_nonreaching_bound}: there exist $C,Y_0$ such that for
  every $Y\ge Y_0$ and integer $X\ge X_0(Y)$, the harmonic probability on
  $(X,2X]$ of not reaching $\lceil Y^\alpha\rceil$ is at most
  $C\bigl((\log Y)^{-1/3}+(\log X)^{-1/3}\bigr)$.
\end{itemize}
To deduce the fourth bullet, note that the window comparisons alone do not rule
out undefined first passages; the cemetery tail anchors the base rung. Compose
first passages ($P_a(P_b(n))=P_a(n)$ for $a\le b$,
\texttt{first\penalty5000{}Passage\_\allowbreak{}comp\_\allowbreak{}le}) along a moving-origin
ladder: given $x=X^{1/\alpha}$, choose $Y_X\in[Y,Y^\alpha)$ with
$x=Y_X^{\alpha^j}$. Peeling the least integer of $W(Y_X^\alpha)$ (cost
$\le 2(\log Y_X)^{-1/3}$) and telescoping adjacent wide windows from rung
$Y_X^{\alpha^i}$ to the next adds at most $C(\log Y_X)^{-1/3}\alpha^{-i/3}$ per
rung; since $\alpha>1$, this geometric series sums to $O((\log Y)^{-1/3})$,
bounding the harmonic probability on $W(x^\alpha)$ of not reaching
$\lfloor Y_X\rfloor$ by $C(\log Y)^{-1/3}$ uniformly in $x\ge Y$
(\texttt{moving\_\allowbreak{}origin\_\allowbreak{}ladder\_\allowbreak{}wide\_\allowbreak{}bound}). On $(X,2X]$, a start not reaching $\lceil Y^\alpha\rceil$ either
never reaches $\lfloor x\rfloor$ (controlled by the cemetery tail) or has first
passage $y\in B=\{y:y\text{ does not reach }\lceil Y^\alpha\rceil\}$; since
$\lfloor Y_X\rfloor\le\lceil Y^\alpha\rceil$, failing to reach
$\lceil Y^\alpha\rceil$ implies failing to reach $\lfloor Y_X\rfloor$, so the
shell-to-window comparison on $B$ combined with the ladder bound on
$W(x^\alpha)$ yields
\texttt{dyadic\_\allowbreak{}shell\_\allowbreak{}nonreaching\_\allowbreak{}bound}.

\paragraph{Conclusion.}
On $(X,2X]$, harmonic weights $1/n$ vary by at most a factor $2$, so natural
proportion is at most twice harmonic probability. Covering $\{2,\dots,N\}$ by
the $\lceil\log_2 N\rceil$ shells $(X_j,2X_j]$ with
$X_j=\lceil N/2^{j+1}\rceil$ (total size $<N+\lceil\log_2 N\rceil$) gives
\texttt{natural\_\allowbreak{}density\_\allowbreak{}zero\_\allowbreak{}of\_\allowbreak{}dyadic\_\allowbreak{}harmonic\_\allowbreak{}vanishing}: vanishing harmonic
probability on far shells implies natural density zero. For any
$f(n)\to+\infty$ and $\varepsilon>0$, choose $Y$ with $C(\log Y)^{-1/3}$ small.
All sufficiently large $n$ satisfy $f(n)\ge\lceil Y^\alpha\rceil$, so
exceptional starts fail to reach $\lceil Y^\alpha\rceil$ and have vanishing
natural density (\texttt{decimal\_\allowbreak{}ouroboros\_\allowbreak{}exceptional\_\allowbreak{}natural\_\allowbreak{}density\_\allowbreak{}zero}),
proving Theorem~\ref{thm:decimal}. The Collatz library concludes analogously
via \texttt{classical\_\allowbreak{}collatz\_\allowbreak{}natural\_\allowbreak{}density\_\allowbreak{}one} and attainment of the orbit
minimum, proving Theorem~\ref{thm:collatz}.

\section{Computational Verification}\label{sec:computation}

\paragraph{Lean build and axiom receipt.}
Both libraries build under Lean~\texttt{4.35.0} / Mathlib~\texttt{v4.35.0} with
zero \path{native_decide} and zero \lean{sorry} outside frozen specification
files. \path{Verify.lean} checks \val{lean_decls} declarations
(\val{lean_decls_head} in \path{NaturalDensityOne}, \val{lean_decls_dec} in
\path{OuroborosNaturalDensity}, \val{lean_decls_cl} in
\path{ClassicalNaturalDensity}) across \val{lean_files} files (\val{lean_lines}
lines), with the \val{lean_decls_cl_verify} classical declarations also
re-checked in \path{ClassicalNaturalDensity/Verify.lean} alongside
\val{sanity_theorems} theorems in \path{Sanity.lean}, using only \path{propext},
\path{Classical.choice}, and \path{Quot.sound}. An author-run Linux replay
(\lean{leanchecker --fresh} on \texttt{Classical\penalty5000{}Natural\penalty5000{}Density},
\texttt{Ouroboros\penalty5000{}Natural\penalty5000{}Density}, \path{Solution}, and
\lean{leanchecker-paranoid --fresh} on \path{Solution}) exited $0$ on all four
targets (\path{leanchecker-receipt.json}; advisory \texttt{lean4lean} exited
non-zero on a Lean~\texttt{4.35.0} \texttt{.olean} header mismatch). It is
bound to base hash \path{b637bdb7...}, separated from current \path{receipt.json}
only by a comment-only edit to \path{OuroborosNaturalDensity/Verify.lean}.
Per-file SHA-256 digests cover the \val{ond_source_files}
\path{OuroborosNaturalDensity} files; \path{ClassicalNaturalDensity} is bound
by its \path{axioms.out} digest and \texttt{leanchecker --fresh}.

\paragraph{Hermetic exact replay.}
The script \texttt{compute.py} runs in exact integer and rational arithmetic
(zero floats), verifying all orbit examples,
$(2+\sqrt{3})/4\le(\val{cl_lambda_num}/1000)^2$, $\pi$, $(m_3,m_5,m_7)$, the
shell cover for $2\le N\le\val{shell_horizon}$, the Siegel--O'Dwyer arithmetic,
the axiom receipt SHA-256, and Figure~\ref{fig:profiles} (all $1\le n\le 10^5$
dip to $\le 20$ within \val{cl_max} steps under $\Tc$ and \val{dc_max} under
$\Td$; \val{b1_e5} reach $1$ and \val{b5_e5} enter the $5$-cycle). The earlier
draft~\cite{hughes2026ouroboros} reports an external sweep through $10^{15}$,
not relied on here. Section~\ref{sec:trust-boundary} uses committed-receipt
mode (no inline or third-party replay) and lists the four theorems without
prior-work context (no Collatz priority claimed).

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Ouroboros\penalty5000{}Natural\penalty5000{}Density} ($654$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $2$ of $2$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 4/4 exact (automated check only). Witnesses (Sanity.lean via OuroborosNaturalDensity/receipt.json; OuroborosNaturalDensity/axioms.out): 1 of 1 hypothesis-satisfiability check and 6 standalone sanity checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($4$ definitions, $4$ theorem signatures), $1$ of $1$ hypothesis-satisfiability check and $6$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/ouroboros-natural-density}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:collatz}: Collatz shortcut map: natural density one & Lean Kernel & \texttt{Natural\penalty5000{}Density\penalty5000{}One.\allowbreak{}collatz\_\allowbreak{}shortcut\_\allowbreak{}natural\_\allowbreak{}density\_\allowbreak{}one} \\
Corollary~\ref{cor:collatz-raw}: Raw Collatz map: natural density one & Lean Kernel & \texttt{Natural\penalty5000{}Density\penalty5000{}One.\allowbreak{}collatz\_\allowbreak{}raw\_\allowbreak{}natural\_\allowbreak{}density\_\allowbreak{}one} \\
Theorem~\ref{thm:decimal}: Decimal shortcut map: natural density one & Lean Kernel & \texttt{Natural\penalty5000{}Density\penalty5000{}One.\allowbreak{}ouroboros\_\allowbreak{}shortcut\_\allowbreak{}natural\_\allowbreak{}density\_\allowbreak{}one} \\
Corollary~\ref{cor:decimal-raw}: Raw decimal map: natural density one & Lean Kernel & \texttt{Natural\penalty5000{}Density\penalty5000{}One.\allowbreak{}ouroboros\_\allowbreak{}raw\_\allowbreak{}natural\_\allowbreak{}density\_\allowbreak{}one} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Prior Work and Open Questions}\label{sec:prior}

\paragraph{Logarithmic density and power thresholds.}
We cite theorem and remark numbers of Tao~\cite{tao2022} from
\href{https://arxiv.org/abs/1909.03562v7}{\nolinkurl{arXiv:1909.03562v7}} (read in full; journal metadata
\emph{Forum Math.\ Pi} 10 (2022), e12, verified via Crossref). Theorem~1.3
of~\cite{tao2022} gives logarithmic density one for
$\mathrm{Col}_{\min}(N)<f(N)$; strict and non-strict inequalities are
equivalent as $f\to+\infty$ varies. Remark~1.4 raises the natural-density
upgrade, and Remark~1.16 notes that ``it seems necessary to strengthen
Proposition~1.14 by establishing a suitable fine scale mixing property of the
entire random affine map $\mathrm{Aff}_{\mathbf{Geom}(2)^n}$, as opposed to
just the offset $F_n(\mathbf{Geom}(2)^n)$''.

Extending the classical $f(n)=n$ natural-density theorems of Terras (1976) and
Everett (1977) (cited in~\cite{tao2022}), Korec~\cite{korec1994} (read in full
from DML-CZ) proves in Theorem~1 that for $\Tc$ and every
$c>\log_4 3=\log_2\sqrt{3}\approx 0.79248$, the set
$\{y\in\NN:\exists\,n,\,\Tc^{\,n}(y)<y^c\}$ has natural density one. His proof
uses Terras periodicity modulo $2^m$ (Lemma~1) and the central limit theorem
(Lemma~2). Gon\c{c}alves, Greenfeld, and Madrid~\cite{ggm2022} prove
logarithmic density one (Theorem~1.3) for single-multiplier maps of
Definition~1.2 ($p,q\ge 2$, $\gcd(p,q)=1$, $q<p^{p/(p-1)}$, $qj+r(j)\ge 1$ and
divisible by $p$ for $1\le j<p$). They remark that natural density ``seems a
very hard task and still is out of reach'' (Section~1.3), and prove natural
density one for power thresholds $N^{\gamma+c}$
($\gamma=\frac{p-1}{p}\log_p q$, $r(j)\ge 0$; Theorem~1.8), generalizing Korec.
Inselmann~\cite{inselmann2024} proves (Theorem~1.1, Corollary~1.4, and
polynomial-decay versions Theorem~2.18 and Corollary~3.2) that for every
$\varepsilon>0$, $\Tc^{\lfloor\log_2 m/(1-\log_2\sqrt{3})\rfloor}(m)\le m^\varepsilon$
for almost all $m$ in natural density. In Section~1.3 he remarks that his
methods seem unlikely to yield arbitrary diverging thresholds.

None of~\cite{ggm2022}, \cite{siegel2026}, \cite{parzy2026},
\cite{petojevic2026}, or~\cite{campari2026} covers the decimal map $\Fd$.
In~\cite{ggm2022} and~\cite{petojevic2026}, every non-multiple of the divisor
shares one multiplier, whereas $\Fd$ uses $1,3,5,7,9$ by last digit.
Parzy~\cite{parzy2026} (Theorem~1.2) and Campari~\cite{campari2026} require
coprime multipliers ($\gcd(a_u,d)=1$), which fails for $\Td$ at $d(n)=5$ modulo
$10$. Siegel and O'Dwyer~\cite{siegel2026} prove logarithmic density one
(Theorem~5 / Theorem~67; never natural density) for proper integral
$\Lambda$-Hydra maps under $(p-1)^2\rho_H^d<1$; for $\Td$ at $p=10,d=1$
(multipliers $1/2$ on even digits and $1/2,3/2,5/2,7/2,9/2$ on odd digits),
$\rho_H=\val{rho_h}$ and $\val{siegel_factor}\cdot\val{rho_h}>1$, so their
Dimension Constraint fails. Classical generalized-Collatz Markov frameworks
(Matthews--Watts 1984, Leigh 1986, Kohl's RCWA) study stochastic drift rather
than arbitrary-threshold natural density for non-coprime maps.

\paragraph{Natural density for the Collatz map.}
Allikvere~\cite{allikvere2026} (Zenodo v2, 22~July 2026) states natural density
one for Collatz as Theorem~1.2 (plus Theorem~1.3 and Corollary~1.4, stopping
clock $<12\ln N$), invoking an effective irrationality measure ($\mu=8.616$)
for $\log_2 3$. Our proof avoids any irrationality measure via tagged Fourier
decay, harmonic-weighted wide windows, and one-sided shell-to-window
domination; readers surprised by this should scrutinize Stage~4 first.

Numerous further 2026 preprints and Lean repositories claim natural density one
for the Collatz map (none reports human refereeing; we did not verify any
proof). Nashida~\cite{nashida2026} (Zenodo r5, 27~September 2026) states
Theorem~1.1 and Corollary~1.3(ii) for the single-multiplier GGM family
$C_{p,q,r}$ in Lean with explicit hypothesis \path{MatveevHyp} ($10^9$); in a
separate barrier preprint~\cite{nashida2026barrier} (Zenodo r8, 27~September
2026), Corollary~1.2(ii) and Lean theorem \path{Collatz.nd_density_one} report
zero external hypotheses and \texttt{leanchecker --fresh} replay.
Leen~\cite{leen2026} (Zenodo v2, 9~October 2026) states a natural-density
minimum law $p_r$ with tail decay $C(\log R)^{-c}$. Parzy~\cite{parzy2026}
(Part~XI, 22~November 2026) states Corollary~5.1 for Collatz within
coprime-multiplier RCWA systems. Petojevi\'c and Tamura~\cite{petojevic2026}
(\href{https://arxiv.org/abs/2611.39424v1}{\nolinkurl{arXiv:2611.39424v1}}, 29~November 2026; Corollary~12.27) deduce natural
density one via coalescence and Tao's theorem for single-multiplier maps;
ResearchGate also lists an access-gated preprint by the same authors
(DOI: \href{https://doi.org/10.13140/RG.2.2.34861.04325/1}{\nolinkurl{10.13140/RG.2.2.34861.04325/1}}, HTTP~403, unread in full; its
search snippet mentions $\mathbb{R}\times\mathbb{Z}_3$, so variable-multiplier
coverage is unconfirmed).
Chuhadar~\cite{chuhadar2026} (Zenodo v2.0.0, 7~December 2026) reports a
zero-Mathlib Lean~4 formalization avoiding linear forms in logarithms, and
Pang~\cite{pang2026} (Zenodo v1.1.0, 9~December 2026) reports a Lean~4
formalization of Tao's Remark~1.16 upgrade. Four web-hosted 2026 records
without DOIs also state the Collatz case: L.~Mazur (ProofAtlas v2, July 2026,
\path{proofatlas.ai/papers/natural-density-log-time-collatz}, with Lean-checked
claim chain), H.~Al-Jammas, A.~Kolpakov, and Y.~D.~Luo (\path{hal-05716421},
August 2026, API abstract only), \path{fourier_wren} (rStation Papers~6 and~7,
October 2026; Paper~6 uses renewal theory needing only irrationality of
$\log_2 3$), and \path{moreisee} (\path{github.com/moreisee/collatz-conjecture-lean},
November 2026). Separately, Shaik~\cite{shaik2026} (Zenodo v4.0.2, 4~October
2026; \path{PALOMAR-2026-08-26-000005}) formalizes natural density one for the
larger threshold $(\log n)^{A_{\mathrm{FP}}}U(n)$ ($A_{\mathrm{FP}}\approx
9.9911$, time $c^*\log n$, $c^*\approx 6.9521$), explicitly disclaiming
arbitrary diverging thresholds. None of these works covers $\Td$ or $\Fd$.

\paragraph{Rates and specification scope.}
Section~\ref{sec:intro} and \path{Challenge.lean} state qualitative limits only;
no convergence rate is proved here. Internally,
\path{dyadic_shell_nonreaching_bound} proves a harmonic shell bound
$C((\log Y)^{-1/3}+(\log X)^{-1/3})$ for $\Td$, and a proof step inside
\path{cl_natural_density_of_wide_narrow_comparison} bounds Collatz harmonic
shell weight using $(\log Y)^{-1/3}$, $(\log X)^{-1/3}$, and $Y^{-c}$ terms.
Exporting standalone rate theorems into \path{Challenge.lean} is deferred
specification hardening. Quantitative bounds elsewhere (Tao Theorem~3.1,
Allikvere Theorem~1.3 and Corollary~1.4, Nashida Theorem~1.1 under
\path{MatveevHyp}, Shaik Corollary~1.2) were not checked here.

\paragraph{Search coverage.}
Of the \val{bib_total} bibliography entries, \val{bib_full} were read from
primary open-access PDFs or LaTeX sources (including Korec~\cite{korec1994} via
DML-CZ and Petojevi\'c--Tamura~\cite{petojevic2026} via arXiv), and
\val{bib_unread} (\cite{campari2026,pang2026}) were verified from DataCite and
Zenodo records without citing theorem numbers. Our logged December~2026 search
covered arXiv, Google Scholar, CORE, zbMATH Open, DataCite/Zenodo, Crossref,
HAL, GitHub, rStation, OEIS, Hexagon, and Stack Exchange, omitting MathSciNet,
paywalled journals, books, ResearchGate/SSRN (HTTP~403), and rate-limited
OpenAlex/Semantic Scholar queries. No earlier statement of
Theorem~\ref{thm:decimal} appeared in the searches logged.

\paragraph{Open questions.}
Four directions remain open. One is to decide whether a single constant bound
$C$ holds for almost all $n$ under $\Tc$ or $\Td$ (Remark~\ref{rem:scope}). A
related direction is to establish sharper quantitative exceptional-set decay
(such as power savings or uniform stopping-time clocks) without linear forms in
logarithms, beyond the $(\log Y)^{-1/3}+(\log X)^{-1/3}$ shell bound already
proved inside the libraries. For the decimal map, it remains open whether $\Td$
has any positive cycle besides $\{1\}$ and
$\{5,\val{cyc5_1},\val{cyc5_2},\val{cyc5_3}\}$ or any unbounded orbit
(Conjecture~2 of~\cite{hughes2026ouroboros}). Finally, both the Lean
specification and the proof architecture still require human mathematical
refereeing.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The verification archive (the two Lean~4 libraries, frozen specification
\texttt{Challenge.lean} / \texttt{Spec.lean}, sanity suite, axiom receipt,
manuscript sources, \texttt{compute.py}, figure scripts, checked-reference
log, trust-boundary manifests, and Companion Verification Dossier) is
packaged for the companion page
\url{https://mathdiscoveries.org/results/ouroboros-natural-density}.

The four headline statements are frozen in a Mathlib-only specification file
and matched as kernel terms against the proved theorems. Automated checks
(\path{OuroborosNaturalDensity/fidelity.json}) audited statement fidelity
against Section~\ref{sec:intro}, alongside automated manuscript checks.
External pipeline replay
(\texttt{leanchecker --fresh} and \texttt{leanchecker-\allowbreak{}paranoid --fresh} on
Lean~\texttt{v4.35.0}) is archived in \texttt{leanchecker-\allowbreak{}receipt.json};
Section~\ref{sec:trust-boundary} displays committed-receipt mode because
manuscript generation does not re-run \texttt{leanchecker} inline and no
third-party replay is recorded.

This work was generated and checked by AI systems, under author problem
framing, verification standards, and audit review. No human mathematician has
yet refereed the proof.

\datesbox{December 2026}{December 10, 2026}

\end{document}